\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage{enumitem,booktabs,array,microtype,xcolor,xurl,hyperref}
\definecolor{darkblue}{rgb}{0,0,0.7}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,urlcolor=darkblue,
pdftitle={Twist-knot trace fields and algebraic independence of volumes},pdfauthor={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\setlist[enumerate]{label=\textnormal{(\roman*)},ref=\roman*,itemsep=2pt}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ga}{\mathbb G_a}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\vol}{vol}

\DeclareMathOperator{\Li}{Li}

\newcommand{\B}{B_{\Q}}
\newcommand{\Pq}{P_{\Q}}
\newcommand{\MT}{\operatorname{MT}}
\newcommand{\ts}{\hspace{.3pt}}
\makeatletter
\g@addto@macro\@settitle{\vskip5pt\begin{center}\normalfont\normalsize\itshape Communicated by Igor Pak\end{center}}
\makeatother
\title[Twist-knot trace fields and volumes]{Twist-knot trace fields and\\ algebraic independence of volumes}
\date{December 13, 2026}

\begin{document}
\begin{abstract}
Assuming the December 2026 period orbit bound and \'etale realization statement of OpenAI, together with the compatible presentation of length-two path motives at number-field points, we prove that the volumes of all hyperbolic twist knots, with one representative up to mirror image, are algebraically independent together with $\pi$.  We state these assumptions explicitly.  We also record the resulting answers to classical questions about hyperbolic volumes, Milnor's rational-angle Lobachevsky values, and Neumann's stable scissors congruence conjecture.  The general period implication and several of these consequences are already available from recent conditional work of Goel and Krisman; they are not claimed here as separate new results.  To establish the independence of anti-invariant Bloch classes needed for the volume theorem, we prove unconditionally that the degree-$d$ Riley polynomial of a twist knot has Galois group $S_d$ for every $d\geq2$.  These Galois groups place the corresponding classes in irreducible representations of distinct dimensions, proving the rational independence required by the period argument.
\end{abstract}
\maketitle
\markboth{TWIST-KNOT TRACE FIELDS AND VOLUMES}{TWIST-KNOT TRACE FIELDS AND VOLUMES}

\section{Introduction}

\subsection{Foreword}
The volume of a complete hyperbolic $3$-manifold is a topological invariant with an explicit analytic description.  It can be computed from ideal tetrahedra using the dilogarithm, and it is a regulator of an algebraic $K$-theory class.  These descriptions have long suggested that volume should have strong transcendence properties.  Converting this expectation into an arithmetic statement about even two concrete knot complements has remained difficult.

Gromov asked whether two finite-volume hyperbolic $3$-manifolds can have an irrational ratio of volumes~\cite[p.~42]{Gro81}.  Thurston asked whether these volumes are not all rationally related~\cite[Problem~23]{Thu82}.  Neumann and Zagier emphasized the lack of arithmetic information about individual volumes in their foundational study of volume under Dehn filling~\cite{NZ85}.  Much later, Gabai, Meyerhoff and Milley listed universal irrationality as a folklore problem~\cite[Problem~10.32]{GMM10}.  These questions concern different strengths of arithmetic information: an irrational ratio, infinite rational rank, irrationality of every individual volume, and algebraic independence are distinct assertions.

The relevant algebraic structure was developed through the work of Bloch, Borel, Suslin, Dupont, Goncharov, and Neumann--Yang; see~\cite{Blo00,Bor77,DS82,Dup01,Gon99,NY95,NY99,Sus91}.  An oriented finite-volume hyperbolic $3$-manifold has a rational Bloch invariant over its invariant trace field, and the Bloch--Wigner regulator of this invariant is its volume.  Borel's theorem controls all conjugate regulator coordinates together.  It does not assert that a single coordinate detects every nonzero class.  This distinction is central both to the classical conjectures and to the proof below.

An important unconditional advance is the proof by Calegari, Dimitrov and Tang that $1$, $\zeta(2)$, and $L(2,\chi_{-3})$ are linearly independent over $\Q$~\cite{CDT24}, where $\chi_{-3}$ is the nontrivial character modulo $3$.  The relation $V_2=(3\sqrt3/2)L(2,\chi_{-3})$ illustrates the arithmetic subtlety: irrationality of this $L$-value alone does not imply irrationality of the figure-eight knot volume, because of the algebraic factor.  The conditional conclusions below are stronger and concern simultaneous independence for infinitely many knots.

The announced period results of December 2026 change the conditional picture.  The period orbit bound of OpenAI~\cite{OAI26a}, together with the realization input of~\cite{OAI26b}, gives a mechanism for converting independent motivic extension classes into algebraically independent periods.  Goel states a general version for mixed Tate extension periods~\cite[Cor.~1.3]{Goe26}.  Krisman proves the algebraic independence of $\pi$ and the volume of each finite-volume hyperbolic $3$-manifold~\cite[Thm.~C]{Kri26}, and gives a corresponding rank bound for several complex volumes.  All transcendence assertions in the present paper remain conditional on the precise inputs stated in Section~\ref{sec:hypotheses}.

Our main purpose is to prove, under these period assumptions, simultaneous algebraic independence of the volumes of all hyperbolic twist knots.  To establish the independence of Bloch classes required by the period argument, we compute the Galois groups of their trace fields.  This arithmetic step is unconditional.

\subsection{The conditional volume theorem}
Throughout, hyperbolic space has sectional curvature $-1$.  A \emph{hyperbolic knot} is a knot $K\subset S^3$ whose complement admits a complete hyperbolic metric of finite volume.  Its volume means $\vol(S^3\setminus K)$.  We use the standard double-twist notation $J(2,2n)$ for twist knots, with $n\in\Z$; the exceptions $n=0,1$ are the unknot and the trefoil.  The conventions and mirror equivalences are reviewed in~\cite[\S2]{Mor12}.

For $d\geq2$, let $K_d$ be the twist knot with $d+2$ crossings, taking one representative of each mirror pair.  Equivalently,
\begin{equation}\label{eq:knot-index}
 K_d=\begin{cases}J(2,d+1),&d\text{ odd},\\J(2,-d),&d\text{ even},\end{cases}
 \qquad M_d=S^3\setminus K_d,\qquad V_d=\vol(M_d).
\end{equation}
Thus the family starts with $4_1,5_2,6_1,7_2,8_1,\ldots$.  A mirror pair has the same volume, which explains the convention of taking it only once.

A set of complex numbers is \emph{algebraically independent} over a field if no nonzero polynomial over that field vanishes at any finite list of distinct members.  For an infinite set, this means algebraic independence of every finite subset.

We use three external assumptions, denoted A--C.  Assumption A is the period orbit bound of~\cite[Thm.~7.3]{OAI26a}.  Assumption B is the exact \'etale realization statement, including its integral compatibility, of~\cite[Lem.~3.1]{OAI26b}.  Assumption C extends the compatible presentation of the relevant length-two path motives to algebraic endpoints over number fields.  The last extension is also made explicit in~\cite[\S2]{Kri26}; it is not silently included in the rational-endpoint statement of~\cite{OAI26b}.  Full formulations and the precise consequence needed here appear in Section~\ref{sec:hypotheses}.

\begin{theorem}[Conditional]\label{thm:main}
Assume A--C.  The set $\{\pi\}\cup\{V_d:d\geq2\}$ is algebraically independent over $\Qbar$.  More precisely, for any distinct $d_1,\ldots,d_r\geq2$,
\[
 \trdeg_{\Qbar}\Qbar(\pi,V_{d_1},\ldots,V_{d_r})=r+1.
\]
\end{theorem}

In particular, the twist-knot volumes are linearly independent over $\Q$, each is transcendental, and the ratio of any two distinct volumes in this family is transcendental.  Also,
\[
 \trdeg_{\Qbar}\Qbar(\pi,V_2,V_3,\ldots)=\aleph_0.
\]

\subsection{Arithmetic input for the volume theorem}
To prove Theorem~\ref{thm:main}, we must establish rational independence of the associated anti-invariant Bloch classes.  We obtain this independence by computing the Galois groups of the twist-knot trace fields.

For a lift $\rho:\pi_1(M_d)\to\operatorname{SL}_2(\C)$ of the geometric holonomy, the \emph{trace field} is generated by the numbers $\operatorname{tr}\rho(\gamma)$, and the \emph{invariant trace field} is generated by their squares.  These two fields agree for the knots considered here; we denote the common field by $k_d\subset\C$.  Hoste and Shanahan proved that $[k_d:\Q]=d$ and gave an irreducible degree-$d$ Riley polynomial defining it~\cite{HS01}.

\begin{theorem}\label{thm:galois-intro}
For every $d\geq2$, the normal closure of $k_d$ has Galois group $S_d$ in its action on the $d$ embeddings of $k_d$.
\end{theorem}

This theorem is unconditional.  The Galois-group question was raised by Le and Palmer~\cite{LP22}, who verified the statement computationally for $2\leq d\leq99$.  Here we prove it in order to supply the arithmetic input for Theorem~\ref{thm:main}.

The connection to volumes is made in Section~\ref{sec:bloch}.  For any finite set of indices, pass to a common finite Galois extension of the trace fields.  By Theorem~\ref{thm:galois-intro}, the Bloch classes for index $d$ lie in an irreducible rational representation of this common Galois group of dimension $d-1$, obtained from the standard representation of $S_d$.  These representations have distinct dimensions and hence are nonisomorphic.  Their sum is therefore direct, which proves rational independence of the nonzero anti-invariant Bloch classes in Theorem~\ref{thm:bloch-independence}.  Under A--C, the period theorem then gives the asserted algebraic independence of the volumes together with $\pi$.  This argument applies to every $d\geq2$ and does not require the normal closures of the trace fields to be linearly disjoint.

The proof of Theorem~\ref{thm:galois-intro} occupies Section~\ref{sec:twist-galois}.  We show that the Riley polynomial is squarefree modulo $2$ and has at most one double root modulo every odd prime, with no higher multiple roots.  Consequently every nontrivial finite inertia group is generated by a transposition.  Irreducibility and the absence of a nontrivial extension of $\Q$ unramified at all finite primes then imply that the Galois group is $S_d$.  This last argument is classical; see~\cite[\S4.4]{Ser08}.  The calculation that verifies its hypotheses for the whole Riley family is given explicitly.

\subsection{Relation to previous work}
Several distinctions are necessary when assessing these conclusions.  First, the general passage from independent extension classes to independent periods is already in~\cite[Cor.~1.3]{Goe26}.  Goel's full mixed Tate theorem uses additional universality inputs.  We only need weight two, and give the shorter argument under A--C, following the Galois-image method of~\cite[\S4]{Kri26}.  We make no claim to a new general period theorem.

Second, universal irrationality of hyperbolic manifold volume is already an explicit consequence of~\cite[Thm.~C]{Kri26}.  Even the existence of infinitely many independent manifold volumes follows from the announced extension-period theorem and standard arithmetic manifolds over distinct imaginary quadratic fields; see Section~\ref{sec:arithmetic-prior}.  That construction does not yield knot complements in $S^3$.  The specific contribution here is the simultaneous treatment of the complete twist-knot family, using Theorem~\ref{thm:galois-intro} and an unconditional independence theorem for its Bloch invariants.

Third, Milnor's conjecture about the Lobachevsky function at rational angles and Neumann's conjecture that volume determines stable scissors congruence follow from the same conditional injectivity on the anti-invariant Bloch group, combined with classical results.  We record proofs, with precise references, in Section~\ref{sec:applications}; these are applications rather than separate claims of originality.  The rational spherical simplex problem has already been conditionally answered negatively in the paper communicated by Lewko~\cite{Lew26}.  We recall its explicit counterexample in Section~\ref{sec:spherical}.

The classical questions just mentioned should not be conflated with other conjectures bearing the same names.  Our argument concerns Bloch classes, not arbitrary elements of the pre-Bloch group.  It does not prove the full algebraic-argument dilogarithm relation conjecture discussed by Zagier and Neumann, nor Neumann's realization conjecture for trace fields.  The complex-volume deformation conjecture of Neumann--Zagier is a different statement, already addressed by Yoshida~\cite{Yos85}; see Section~\ref{sec:scope}.

The literature search for this manuscript found no earlier proof of the uniform Galois statement in Theorem~\ref{thm:galois-intro}, or of the resulting independence for all twist-knot volumes.  This is a statement about the sources checked, not a guarantee of priority.  In contrast, the immediate conditional consequences identified above are explicitly credited throughout.

\subsection{Outline}
Section~\ref{sec:twist-galois} proves the Galois theorem.  Section~\ref{sec:bloch} recalls rational Bloch groups and proves independence of the twist-knot classes.  Section~\ref{sec:hypotheses} states A--C and derives the required period theorem.  Section~\ref{sec:applications} proves the volume and scissors-congruence consequences.  Section~\ref{sec:remarks} discusses prior implications and the precise scope.  Appendix~\ref{app:cyclotomic} includes a proof of the classical cyclotomic basis statement used for Milnor's conjecture.

\section{Symmetric Galois groups for twist-knot trace fields}
\label{sec:twist-galois}

Recall the knots $K_d$ from \eqref{eq:knot-index}.  We first identify their trace polynomials, and then prove the reduction property that determines their Galois groups.

Define polynomials $f_n\in\mathbb Z[x]$ for all integers $n$ by
\begin{equation}\label{eq:riley-recursion}
 f_0(x)=1,\qquad f_1(x)=x+1,\qquad
 f_{n+1}(x)=(x^2+2)f_n(x)-f_{n-1}(x).
\end{equation}
The recurrence is used in both directions.  In particular,
\[
 f_{-1}(x)=x^2-x+1,\quad
 f_2(x)=x^3+x^2+2x+1,\quad
 f_{-2}(x)=x^4-x^3+3x^2-2x+1.
\]
For $n>0$ the polynomial $f_n$ is monic of degree $2n-1$, and for $n<0$
it is monic of degree $-2n$.  Also $f_n(0)=1$ for every $n$.
For $d\geq2$, put
\begin{equation}\label{eq:Rd-definition}
 R_d(x)=
 \begin{cases}
 f_{(d+1)/2}(x),&d\text{ odd},\\
 f_{-d/2}(x),&d\text{ even}.
 \end{cases}
\end{equation}
Thus $R_d$ is monic of degree $d$ and has constant term~$1$.

\begin{lemma}\label{lem:twist-riley}
The invariant trace field $k_d$ of $K_d$ is generated by a root of
$R_d$, and $R_d$ is irreducible over $\mathbb Q$.
\end{lemma}

\begin{proof}
The standard twist-knot presentation is
\[
 \pi_1(S^3\setminus J(2,2n))
 =\langle a,b\mid w^n a=bw^n\rangle,
 \qquad w=ba^{-1}b^{-1}a.
\]
In a parabolic normalization of its holonomy representation, take
\[
 A=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 B=\begin{pmatrix}1&0\\x&1\end{pmatrix}.
\]
Here $x\ne0$, since the geometric representation is nonabelian.  The
matrix $W=BA^{-1}B^{-1}A$ has determinant $1$ and trace $x^2+2$.
Direct multiplication gives
\[
 W^0A-BW^0=\begin{pmatrix}0&1\\-x&0\end{pmatrix},\qquad
 WA-BW=(x+1)\begin{pmatrix}0&1\\-x&0\end{pmatrix}.
\]
Cayley--Hamilton, also applied backwards to the invertible matrix $W$,
therefore gives
\[
 W^nA-BW^n=f_n(x)\begin{pmatrix}0&1\\-x&0\end{pmatrix}
 \quad(n\in\mathbb Z).
\]
The geometric parameter is consequently a root of $f_n$.
All traces are polynomials in $x$, while $\operatorname{tr}(AB)=2+x$,
so the ordinary trace field is $\mathbb Q(x)$.  In this parabolic
normalization the invariant trace field is also $\mathbb Q(x)$:
it is contained in that field and contains both
$(\operatorname{tr}(AB))^2=(2+x)^2$ and
$(\operatorname{tr}(AB^{-1}))^2=(2-x)^2$, whose difference is $8x$.
Hoste and Shanahan proved that this trace field has degree equal to the
crossing number minus two.  The crossing number is $2n+1$ for $n>0$
and $2-2n$ for $n<0$.  Thus its degree is exactly $\deg f_n=d$.
The degree-$d$ monic polynomial $R_d$ vanishing at $x$ must therefore
be its minimal polynomial.  See~\cite{HS01,DT16} for the degree theorem and~\cite[\S2, Lem.~2.1]{Mor12} for the parabolic presentation and polynomial conventions.  Our $f_n(x)$ is Morifuji's $\phi_n(-x)$.  Equivalently, $R_d$ is precisely the polynomial $\Lambda_d$ in~\cite[Thm.~2.1]{LP22}.
\end{proof}

\begin{lemma}\label{lem:twist-mod-primes}
The reduction of $R_d$ modulo $2$ is squarefree.  Modulo each odd prime,
$R_d$ is either squarefree or has precisely one multiple root in an
algebraic closure of the residue field; in the latter case that root
has multiplicity exactly two.
\end{lemma}

\begin{proof}
Put $m=2d+1$ and $\epsilon=(-1)^{d+1}$.  The recurrence
\eqref{eq:riley-recursion} gives the Laurent-polynomial identity
\begin{equation}\label{eq:quadrinomial}
 u^d(u^2+1)R_d(u-u^{-1})
 =F(u):=u^{m+1}+\epsilon u^m+u-\epsilon.
\end{equation}
For completeness, writing $x=u-u^{-1}$ transforms $x^2+2$ into
$u^2+u^{-2}$.  Solving the recurrence then gives
\[
 f_n(u-u^{-1})=
 \begin{cases}
 \displaystyle u^{1-2n}
 \frac{u^{4n-1}(u+1)+(u-1)}{u^2+1},&n>0,\\[6pt]
 \displaystyle u^{-2k}
 \frac{u^{4k+1}(u-1)+(u+1)}{u^2+1},&n=-k<0.
 \end{cases}
\]
These are exactly \eqref{eq:quadrinomial} in the two parity cases.
An elementary differentiation gives the further polynomial identity
\begin{equation}\label{eq:quadratic-critical}
 u(u+\epsilon)F'(u)
 =\big((m+1)u+m\epsilon\big)F(u)+Q(u),
 \qquad Q(u)=m+2\epsilon u-mu^2.
\end{equation}

First work over an algebraic closure of a field of odd characteristic.
Every root $a$ of $F$ satisfies $a\ne0,-\epsilon$, because
$F(0)=-\epsilon$ and $F(-\epsilon)=-2\epsilon$.
The polynomial $Q$ is nonzero and has degree at most two, since its
linear coefficient $2\epsilon$ is nonzero.  If $a$ had multiplicity
$s\geq4$ in $F$, the left side of \eqref{eq:quadratic-critical}
would vanish to order at least $s-1\geq3$, and the first term on the
right to order at least $s\geq4$.  This would force $Q$ to have a
zero of order at least three, a contradiction.  Thus every root of
$F$ has multiplicity at most three.  This reasoning remains valid
when the characteristic divides $s$, since differentiation can then
only increase the lower bound for the vanishing order of $F'$.

If $a$ has multiplicity three in $F$, the same identity forces $a$
to be a double root of $Q$.  Necessarily $m\ne0$ in the residue field,
and $Q(a)=Q'(a)=0$ gives
\[
 a=\epsilon/m,\qquad m^2=-1,\qquad a^2=-1.
\]
Therefore every multiple root of $F$ away from $u^2+1=0$ has
multiplicity exactly two.

Consider now the map $x=u-u^{-1}$.  Away from $u^2+1=0$ it is
unramified.  At a point $a$ with $a^2=-1$ it has local degree two,
and $u^2+1$ has a simple zero.  Consequently, if $R_d$ has a root
of multiplicity $r$ at $x(a)$, the left side of
\eqref{eq:quadrinomial} has multiplicity $1+2r$ at $a$.
The bound of three just proved implies $r\leq1$: every root of
$R_d$ arising at a branch point is simple.

Any multiple root $x_0$ of $R_d$ therefore comes from a nonbranch
point $a$, and has multiplicity two.  At such a point $F(a)=F'(a)=0$,
so $Q(a)=0$.  If the characteristic divides $m$, then
$Q(a)=2\epsilon a\ne0$, a contradiction.  Otherwise $Q(a)=0$
implies
\[
 m(a-a^{-1})=2\epsilon,
 \qquad x_0=2\epsilon/m.
\]
There is thus at most one possible multiple root of $R_d$.
This also treats primes dividing $m^2+1$ or $m\pm1$, and includes
characteristic three without an exception.

In characteristic two, \eqref{eq:quadrinomial} instead reads
\[
 F(u)=(u+1)(u^m+1),\qquad u^2+1=(u+1)^2,
\]
so that
\[
 u^dR_d(u+u^{-1})=\frac{u^m+1}{u+1}.
\]
Since $m$ is odd, $u^m+1$ is separable.  The quotient on the right
is therefore squarefree, and its value at $u=1$ is $m=1$ in the
residue field.  All its roots are nonzero and different from $1$.
The map $u\mapsto u+u^{-1}$ is unramified there, because its
derivative is $1+u^{-2}$, whose only zero is $1$.  Every root of
$R_d$ can be lifted through this map: it has a nonzero solution of
$u^2+xu+1=0$.  The lift is not $1$, since $R_d(0)=1$.
The squarefreeness of the quotient therefore implies the
squarefreeness of $R_d$.
\end{proof}

\begin{theorem}\label{thm:twist-symmetric-galois}
For every $d\geq2$, the Galois group of the normal closure of the
trace field of $K_d$, acting on its $d$ embeddings, is $S_d$.
\end{theorem}

\begin{proof}
Let $N$ be the splitting field of $R_d$ and let $G$ be its Galois
group acting faithfully on the $d$ roots.  Irreducibility makes this
action transitive.  Because $R_d$ is monic, all roots are algebraic
integers.  Fix a prime of $N$ above a rational prime $\ell$.
An inertia element preserves the reduction of each root.  By
Lemma~\ref{lem:twist-mod-primes}, the reduced roots are all distinct,
except possibly for one pair when $\ell$ is odd.  Hence the inertia
subgroup is trivial or is generated by a single transposition.
At $\ell=2$ it is trivial.  In particular there is no hidden wild
ramification case: any nontrivial inertia subgroup has order two
at an odd prime.

Let $H$ be the normal subgroup generated by the inertia subgroups
at all finite primes of $N$.  The fixed field $N^H$ is unramified
at every finite prime of $\mathbb Q$.  Minkowski's discriminant
bound implies that $\mathbb Q$ has no nontrivial finite extension
unramified at every finite prime; hence $N^H=\mathbb Q$ and $H=G$.
Thus $G$ is a transitive subgroup of $S_d$ generated by transpositions.
Form the graph whose vertices are the roots and whose edges are
the generating transpositions.  Its connected components are the
orbits of the generated group, so the graph is connected.  Edge
transpositions of a connected graph generate the full symmetric
group.  Therefore $G=S_d$.
\end{proof}

Theorem~\ref{thm:twist-symmetric-galois} proves Theorem~\ref{thm:galois-intro}.  The final inertia argument is the standard one illustrated in~\cite[\S4.4, Remark~2]{Ser08}; the preceding root calculation verifies all of its local hypotheses for these polynomials.

\section{Bloch groups and twist-knot invariants}\label{sec:bloch}

\subsection{Definitions and standard facts}
For a field $F\subset\C$, let $\Pq(F)$ be the $\Q$-vector space on symbols $[z]$, $z\in F\setminus\{0,1\}$, modulo the five-term relations
\begin{equation}\label{eq:five-term}
 [x]-[y]+[y/x]-\left[\frac{1-x^{-1}}{1-y^{-1}}\right]
       +\left[\frac{1-x}{1-y}\right]=0,
\end{equation}
whenever the terms are defined.  This is the rational \emph{pre-Bloch group}.  The rational \emph{Bloch group} is
\begin{equation}\label{eq:bloch-boundary}
 \B(F)=\ker\left(\partial:\Pq(F)\longrightarrow
 \bigwedge\nolimits_{\Q}^{2}(F^\times\otimes_{\Z}\Q)\right),
 \qquad \partial[z]=z\wedge(1-z).
\end{equation}
Here multiplicative elements of $F^\times$ are written additively inside the tensor product and exterior power.

The dilogarithm is $\Li_2(z)=\sum_{n\geq1}z^n/n^2$ for $|z|<1$, continued analytically.  The Bloch--Wigner dilogarithm is the real-valued single-valued function
\[
 D(z)=\operatorname{Im}\Li_2(z)+\arg(1-z)\log|z|,
\]
with its continuous extension at the usual branch cuts.  It satisfies the five-term relation and $D(\bar z)=-D(z)$, so it defines a regulator $D:\B(F)\to\R$ at the chosen embedding $F\subset\C$.

We will use the following standard facts.  For a number field $F$ with $r_2(F)$ conjugate pairs of complex embeddings,
\begin{equation}\label{eq:borel-rank}
 \dim_{\Q}\B(F)=r_2(F),\qquad \B(\Q)=0.
\end{equation}
The regulator consisting of one coordinate $D\circ\sigma$ for every conjugate pair is injective.  For a finite Galois extension $L/F$, restriction is injective and identifies
\begin{equation}\label{eq:descent}
 \B(F)=\B(L)^{\Gal(L/F)}.
\end{equation}
These statements follow from Borel's theorem, the identification with rational $K_3^{\rm ind}$, and restriction and transfer; see~\cite{Bor77,Sus91,NY95}.  We identify a Bloch group with its image after extending the field.  Finally, $\B(\Qbar)$ denotes the direct limit over number fields in~$\C$.

Let $c$ be complex conjugation.  When $c(F)=F$, put
\[
 \B(F)^-=\{b\in\B(F):cb=-b\}.
\]
The superscript refers to the action on the Bloch class, not to a choice of sign for its regulator.

An oriented complete finite-volume hyperbolic $3$-manifold $M$ has a rational Bloch invariant $\beta(M)\in\B(k(M))$, where $k(M)$ is its invariant trace field.  It can be obtained from ideal tetrahedra with algebraic shape parameters, and its regulator is
\begin{equation}\label{eq:volume-regulator}
 D(\beta(M))=\vol(M).
\end{equation}
For closed manifolds the invariant is defined rationally; this is sufficient for every argument below.  We use the normalization of~\cite[Thms.~1.1--1.3]{NY99}.

\subsection{Independent classes for all twist knots}
Let $\beta_d=\beta(M_d)\in\B(k_d)$, using the geometric embedding and the orientation for which \eqref{eq:volume-regulator} is positive.  Define
\[
 \delta_d=\beta_d-c\beta_d\in\B(\Qbar)^-.
\]
Although $c$ need not preserve $k_d$, this expression is defined over its normal closure, which is stable under complex conjugation.

\begin{theorem}\label{thm:bloch-independence}
The classes $\delta_d$, $d\geq2$, are linearly independent over $\Q$.
\end{theorem}

\begin{proof}
Take a finite set of indices and a finite Galois extension $L/\Q$ in $\C$ containing all of their normal closures.  Put $G=\Gal(L/\Q)$.  For each $d$, let $X_d$ be the set of embeddings $k_d\hookrightarrow L$.  Its cardinality is $d$.  There is a $G$-equivariant linear map
\[
 \Phi_d:\Q[X_d]\longrightarrow\B(L),\qquad e_\sigma\longmapsto\sigma\beta_d.
\]
The sum of all basis vectors maps to a $G$-invariant class, hence to zero by \eqref{eq:descent} and $\B(\Q)=0$.  Therefore the image of $\Phi_d$ is the image of the augmentation subspace
\[
 A_d=\left\{(a_\sigma)_{\sigma\in X_d}:\sum_{\sigma\in X_d}a_\sigma=0\right\}.
\]
By Theorem~\ref{thm:twist-symmetric-galois}, the action on $X_d$ has image $S_d$.  Thus $A_d$ is its standard irreducible rational representation, inflated to $G$, and has dimension $d-1$.  The restriction of $\Phi_d$ to $A_d$ is nonzero, since $\beta_d\ne0$ by its positive volume.  It is consequently injective.  Its image $W_d\subset\B(L)$ is an irreducible $G$-module of dimension $d-1$.

For distinct indices these modules have distinct dimensions, and are therefore pairwise nonisomorphic.  Semisimplicity of representations of the finite group $G$ over $\Q$ implies that their sum inside $\B(L)$ is direct.  Now $\delta_d\in W_d$, and
\[
 D(\delta_d)=D(\beta_d)-D(c\beta_d)=2V_d>0.
\]
Thus each $\delta_d$ is a nonzero vector in a different direct summand.  They are linearly independent.
\end{proof}

\begin{remark}
The use of distinct standard representations avoids a possible pitfall: distinct trace-field degrees do not by themselves imply disjoint normal closures or independent Bloch invariants.  The representation argument establishes exactly the independence needed here, without either additional assertion.
\end{remark}

\section{The conditional period input}\label{sec:hypotheses}

\subsection{The assumptions A--C}
We state the external input so that the conditional status is unambiguous.  A \emph{compatibly presented system}, in the terminology of~\cite[\S8.1]{OAI26a}, is a cohomological subquotient equipped with compatible rational Betti, algebraic de Rham, and $2$-adic realizations.  It is built from Tate objects and cohomology of smooth varieties, allowing the relative constructions described there.  The specified subobjects must agree under the comparison isomorphisms.

\smallskip\noindent\textbf{Assumption A (period orbit bound).}
For such a system $U$ at a number-field point, let $C_U$ be its comparison matrix in rational Betti and algebraic de Rham bases.  The identity component of the Zariski closure of its $2$-adic Galois image descends, in the Betti marking, to an algebraic group $H$ over $\Q$.  The period orbit statement of~\cite[Thm.~7.3]{OAI26a} holds; in particular,
\begin{equation}\label{eq:period-bound}
 \trdeg_{\Qbar}\Qbar(C_U)\ \geq\ \dim H.
\end{equation}
Here $\Qbar(C_U)$ is the field generated by the entries of~$C_U$.

\smallskip\noindent\textbf{Assumption B (\'etale realization).}
For every number field $F$ and every prime $p$, $p$-adic realization on rational mixed Tate motives over $F$ is an exact tensor functor, with underlying fiber functor equal to the rational Betti functor tensored with $\Q_p$.  It agrees with the geometric comparison on finite diagrams of smooth schemes.  For an integral motivic extension, the realized extension has a compatible integral lift whose reductions modulo $p^a$ are the \'etale images of the motivic reductions.  This is the statement of~\cite[Lem.~3.1]{OAI26b}, including its integral clause.

\smallskip\noindent\textbf{Assumption C (number-field endpoints).}
For every number field $F\subset\C$ and $z\in F\setminus\{0,1\}$, the path motive of $\mathbf P^1\setminus\{0,1,\infty\}$ from the unit tangent at $0$ to $z$, truncated at length two, is compatibly presented.  The subquotients and tensor constructions used for the dilogarithm and Bloch motives are included.  This is the number-field extension of the path presentation in~\cite[\S3]{OAI26b}, stated separately as in~\cite[\S2]{Kri26}.

These are assumptions for this paper.  In particular, the result below is not an unconditional transcendence theorem merely because the arithmetic results of Sections~\ref{sec:twist-galois} and~\ref{sec:bloch} are unconditional.

\subsection{Bloch classes as extension periods}
Write $\MT(F)$ for the category of rational mixed Tate motives over a number field $F$, and $\Q(n)$ for the Tate object of weight $-2n$.  We use cohomological period matrices, in which $\Q(-n)$ has period $(2\pi i)^n$.  The relevant extension is an exact sequence
\[
 0\longrightarrow\Q(0)\longrightarrow X\longrightarrow\Q(-2)\longrightarrow0.
\]
The standard Bloch-motive construction associates such an extension $X_b$ to $b\in\B(F)$.  Its extension class $e(b)$ is linear and identifies $\B(F)$ with the weight-two extension group.  In compatible bases, with $t=2\pi i$, one has
\begin{equation}\label{eq:bloch-period}
 C_{X_b}=\begin{pmatrix}1&P(b)\\0&t^2\end{pmatrix},
 \qquad P(b)\in\C/t^2\Q,
 \qquad \operatorname{Im}P(b)=D(b).
\end{equation}
The construction is functorial for field embeddings.  In particular, if $c(F)=F$,
\begin{equation}\label{eq:conjugate-period}
 P(cb)\equiv\overline{P(b)}\pmod{t^2\Q}.
\end{equation}
See~\cite{BD94,Blo00,DG05,Gon99,Sus91} for the extension and regulator identifications, and~\cite[\S3]{Kri26} for an explicit comparison in this normalization.  Only the imaginary regulator and conjugation compatibility are needed here; no formula for the real Chern--Simons period is used.

The role of the Bloch condition can be seen directly from the dilogarithm motive: its weight-two Lie cobracket is $z\wedge(1-z)$.  In a linear combination with boundary zero, after the standard product-of-Kummer correction the intermediate contribution cancels and gives the two-step extension \eqref{eq:bloch-period}.  Its imaginary regulator is the same linear combination of Bloch--Wigner values.  Assumption C makes these extensions and their finite sums and subquotients eligible for Assumption~A.

If $cb=-b$, equations \eqref{eq:bloch-period}--\eqref{eq:conjugate-period} give $\operatorname{Re}P(b)\in t^2\Q$.  Changing the rational Betti lift changes $P(b)$ by an element of $t^2\Q$.  We may therefore choose
\begin{equation}\label{eq:pure-imaginary}
 P(b)=iD(b)\qquad\text{for }b\in\B(F)^-.
\end{equation}

\begin{lemma}\label{lem:etale-injective}
Under Assumption B, the $2$-adic realization map on weight-two extension classes is injective after tensoring with $\Q_2$.
\end{lemma}

\begin{proof}
The integral weight-two motivic group is finitely generated, and the coefficient sequence and the weight-two norm-residue comparison inject its quotient modulo $2^a$ into $H^1(F,\Z/2^a(2))$.  The inverse-limit obstruction vanishes because the groups $H^0(F,\Z/2^a(2))$ are finite.  Passing to the inverse limit and then tensoring with $\Q_2$ gives an injection into $H^1(F,\Q_2(2))$.  Assumption B identifies this map with realization.  This is the standard argument recorded in~\cite[Lem.~4.1]{Kri26}, using~\cite{MS91,Qui73}; the integral compatibility is the reason the last clause of Assumption B is included.
\end{proof}

\begin{theorem}[Conditional weight-two period theorem]\label{thm:period}
Assume A--C.  Let $F\subset\C$ be a number field stable under complex conjugation, and let $b_1,\ldots,b_r\in\B(F)^-$ be linearly independent over $\Q$.  Then $\pi,D(b_1),\ldots,D(b_r)$ are algebraically independent over $\Qbar$.
\end{theorem}

\begin{proof}
Enlarging $F$ to a finite Galois field preserves independence by \eqref{eq:descent}, so assume it is Galois over $\Q$.  Push out $\bigoplus_{j=1}^r X_{b_j}$ along the summation map $\Q(0)^r\to\Q(0)$.  The resulting extension $U$ of $\Q(-2)^r$ by $\Q(0)$ is a subquotient of that direct sum.  By \eqref{eq:pure-imaginary}, its comparison matrix can be chosen as
\begin{equation}\label{eq:joint-matrix}
 C_U=\begin{pmatrix}
 1&iD(b_1)&\cdots&iD(b_r)\\
 0&t^2&&0\\
 \vdots&&\ddots&\\
 0&0&&t^2
 \end{pmatrix}.
\end{equation}
Its entries generate $\Qbar(\pi^2,D(b_1),\ldots,D(b_r))$.

We compute the dimension of the connected $2$-adic Galois image.  Let $\chi$ be the $2$-adic cyclotomic character and let
\[
 N=\Gal(\overline F/F(\mu_{2^\infty}))=\ker\chi.
\]
The realized extension classes are independent in $H^1(F,\Q_2(2))$ by Lemma~\ref{lem:etale-injective}.  Restriction to $N$ is injective on this cohomology group: its kernel is the inflation of
\[
 H^1\bigl(\Gal(F(\mu_{2^\infty})/F),\Q_2(2)\bigr)=0.
\]
To see the vanishing, pass to an open procyclic subgroup of the cyclotomic Galois group.  A generator acts on $\Q_2(2)$ by a scalar different from $1$, so the usual quotient by that scalar minus $1$ is zero; the remaining finite group has zero positive-degree cohomology over $\Q_2$.

On $N$ the extension cocycles are additive homomorphisms.  If their combined image in $\Q_2^r$ were contained in a proper linear subspace, a nonzero linear functional would give a relation among the restricted classes, contradicting injectivity.  Its span is thus all of $\Q_2^r$.  The Zariski closure of an additive subgroup in characteristic zero is its linear span.  Hence the unipotent part of the Galois image contains $\Ga^r$.  The cyclotomic character has infinite image, so the diagonal projection contains a one-dimensional torus.  Consequently $\dim H\geq r+1$.

In matrix coordinates the upper-right entries may be written as $\chi^{-2}$ times ordinary $\Q_2(2)$-cocycles; on $N$ this factor is $1$, so the calculation uses exactly the cocycles just considered.  Assumption A applied to \eqref{eq:joint-matrix} gives
\[
 \trdeg_{\Qbar}\Qbar(\pi^2,D(b_1),\ldots,D(b_r))\geq r+1.
\]
There are only $r+1$ displayed generators, so equality holds.  Adjoining $\pi$ instead of $\pi^2$ is an algebraic extension and leaves the transcendence degree unchanged.  This proves the theorem.
\end{proof}

\begin{corollary}\label{cor:reg-injective}
Under A--C, the single regulator $D:\B(\Qbar)^-\to\R$ is injective.  More generally, the transcendence degree generated by $\pi$ and the regulator values of any finite family in $\B(\Qbar)^-$ equals one plus the dimension of its rational span.
\end{corollary}

\begin{proof}
A nonzero anti-invariant class has transcendental regulator by Theorem~\ref{thm:period} with $r=1$, so its regulator is nonzero.  For a finite family, choose a rational basis of its span; the regulator values of the family and of that basis generate the same field over~$\Qbar$.
\end{proof}

Theorem~\ref{thm:period} is a weight-two instance of the independent-extension-period conclusion in~\cite{Goe26}.  The proof above identifies the smaller input A--C needed for this paper; its Galois-image calculation is the finite-family version of~\cite[Prop.~4.2]{Kri26}.

\section{Consequences for volumes and classical conjectures}\label{sec:applications}

\subsection{All twist-knot volumes}
We can now prove the main volume theorem.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For any finite list of distinct indices, Theorem~\ref{thm:bloch-independence} gives independent anti-invariant classes $\delta_d$ in a common Galois number field.  Their regulator values are $D(\delta_d)=2V_d$.  Theorem~\ref{thm:period}, followed by division by the nonzero rational number $2$, proves the assertion.
\end{proof}

\begin{corollary}\label{cor:twist-consequences}
Assume A--C.  The volumes of all hyperbolic twist knots, with mirrors identified, are linearly independent over $\Q$.  Every nonconstant rational function over $\Qbar$ in finitely many of these volumes is transcendental.  In particular, $V_d/V_e$ is transcendental whenever $d\ne e$.
\end{corollary}

\begin{proof}
The evaluation map from the rational function field in algebraically independent variables is injective.  A nonconstant rational function cannot take an algebraic value, since clearing its denominator would give a nonzero polynomial relation.  Linear independence and the ratio statement are special cases.
\end{proof}

Thus the questions of Gromov and Thurston cited in Section~1 have affirmative conditional answers already within knot complements.  This is stronger than the general manifold existence statements, which also follow immediately from prior conditional period results; see Section~\ref{sec:arithmetic-prior}.

\subsection{Universal irrationality of manifold volume}
The next result is recorded for its relation to the question of Gabai, Meyerhoff and Milley.  It is already Theorem~C of~\cite{Kri26}.

\begin{corollary}[Krisman, conditional]\label{cor:all-manifolds}
Assume A--C.  For every complete finite-volume hyperbolic $3$-manifold $M$, the numbers $\pi$ and $\vol(M)$ are algebraically independent.  In particular, $\vol(M)$ is irrational.
\end{corollary}

\begin{proof}
First orient $M$.  In a common Galois number field, put $b=\beta(M)-c\beta(M)$.  Then $D(b)=2\vol(M)>0$, so $b\ne0$.  Theorem~\ref{thm:period} with one class proves the assertion.  If $M$ is nonorientable, apply the result to its orientable double cover and divide its volume by~$2$.
\end{proof}

This answers~\cite[Problem~10.32]{GMM10} under the stated assumptions.  The proof is a short application of the general period statement and is not asserted to be a new consequence beyond~\cite{Goe26,Kri26}.

\subsection{Milnor's conjecture}
Define the Lobachevsky function by
\[
 \Lambda(\theta)=-\int_0^\theta\log|2\sin t|\,dt.
\]
It satisfies
\begin{equation}\label{eq:lob-relations}
 \begin{gathered}
 \Lambda(-\theta)=-\Lambda(\theta),\qquad\Lambda(\theta+\pi)=\Lambda(\theta),\\
 \Lambda(m\theta)=m\sum_{j=0}^{m-1}\Lambda(\theta+j\pi/m)\qquad(m\geq1).
 \end{gathered}
\end{equation}
Milnor conjectured that these generate every rational linear relation at angles in $\pi\Q$.  He gave the equivalent formulation that the primitive values for each fixed denominator are linearly independent~\cite[\S7.1, p.~159]{Mil80}.

\begin{corollary}[Conditional Milnor conjecture]\label{cor:milnor}
Assume A--C.  For each $N\geq3$, the numbers
\[
 \pi\quad\text{and}\quad\Lambda(\pi a/N)\qquad(0<a<N/2,\ \gcd(a,N)=1)
\]
are algebraically independent over $\Qbar$.  Every rational linear relation among all rational-angle values of $\Lambda$ follows from \eqref{eq:lob-relations}.
\end{corollary}

\begin{proof}
Let $\zeta_N=e^{2\pi i/N}$ and $F=\Q(\zeta_N)$.  The classes $[\zeta_N^a]$ with the indicated indices form a rational basis of $\B(F)$; this classical statement is recalled in~\cite[\S4]{NY95} and proved in Appendix~\ref{app:cyclotomic}.  Their boundaries vanish because roots of unity are torsion in $F^\times$.  They are anti-invariant: conjugation sends $[\zeta_N^a]$ to $[\zeta_N^{-a}]=-[\zeta_N^a]$ in the rational Bloch group.  Since $D(e^{2i\theta})=2\Lambda(\theta)$, Theorem~\ref{thm:period} proves the first assertion.

Here is a direct explanation of the relation formulation.  Work with formal symbols $x(r)$ for $r\in\Q/\Z$, subject to oddness and distribution.  Oddness gives $x(0)=x(1/2)=0$.  Suppose $(a,m)=1$ and $p$ is prime.  Distribution gives
\[
 x(a/m)=p\sum_{j=0}^{p-1}x\bigl((a+jm)/(mp)\bigr).
\]
If $p\mid m$, every symbol on the right has primitive denominator $mp$.  If $p\nmid m$, exactly one term reduces to denominator $m$, namely $x(p^{-1}a/m)$ with the numerator interpreted modulo $m$.  On the space of primitive level-$m$ symbols, multiplication by $p^{-1}$ is a finite-order permutation $P$.  The operator $I-pP$ is invertible over $\Q$: if $P^h=I$, its inverse is
\[
 (I-pP)^{-1}=\frac{I+pP+\cdots+p^{h-1}P^{h-1}}{1-p^h}.
\]
Thus in either case the old symbols reduce to primitive symbols at the new level.  Iteration reduces every finite rational-angle relation to one common primitive level.  The first assertion makes the coefficients there zero.  This proves that only the relations \eqref{eq:lob-relations} are needed.
\end{proof}

The basis statement and its connection with Milnor's question are classical.  Accordingly, Corollary~\ref{cor:milnor} is an immediate conditional application of the extension-period theorem, rather than a consequence requiring the twist-knot Galois calculation.  Values at all denominators together are not algebraically independent: distribution already gives relations between different levels.

\subsection{Rational-angle hyperbolic polyhedra}
Call a hyperbolic polyhedron \emph{rational} if all its dihedral angles lie in $\pi\Q$.  The regular ideal tetrahedron and the regular ideal octahedron are rational, with angles $\pi/3$ and $\pi/2$, respectively.  Write their volumes as $v_3$ and $v_8$.  The classical formulas are
\[
 v_3=D(e^{i\pi/3}),\qquad v_8=4D(i).
\]
Here $D(i)$ is Catalan's constant; see~\cite{Mil80,Vin93}.

\begin{corollary}\label{cor:polyhedra}
Under A--C, $\pi,v_3,v_8$ are algebraically independent.  In particular $v_3/v_8$ is transcendental.
\end{corollary}

\begin{proof}
The nonzero Bloch classes $[e^{i\pi/3}]$ and $[i]$ are defined over $\Q(\sqrt{-3})$ and $\Q(i)$.  In the biquadratic compositum they belong to distinct quadratic-character eigenspaces: the nontrivial automorphism of each quadratic field acts by $-1$, since its invariant subspace is $\B(\Q)=0$.  The classes are therefore independent and anti-invariant.  Apply Theorem~\ref{thm:period}.
\end{proof}

This supplies explicit rational polyhedra with a transcendental volume ratio.  It does not identify every rational hyperbolic polyhedron with a manifold fundamental domain.

\subsection{Neumann's stable scissors congruence conjecture}
Two finite-volume hyperbolic manifolds are \emph{scissors congruent} if fundamental polyhedra can be cut into finitely many pieces and reassembled by isometries.  They are \emph{stably scissors congruent} if adding the same polyhedron to both makes them scissors congruent.  This is the formulation of~\cite[\S2.7]{Neu11}.  Neumann conjectured that stable scissors congruence is determined by volume~\cite[Conj.~2.15]{Neu11}.

\begin{corollary}[Conditional Neumann conjecture]\label{cor:scissors}
Assume A--C.  Two oriented complete finite-volume hyperbolic $3$-manifolds of equal volume are stably scissors congruent.  If they are both compact, or both noncompact, they are scissors congruent.
\end{corollary}

\begin{proof}
Choose a finite Galois number field $L\subset\C$ containing the two invariant trace fields, and put $b=\beta(M_1)-\beta(M_2)\in\B(L)$.  Equality of volumes gives
\[
 D(b-cb)=2\bigl(\vol(M_1)-\vol(M_2)\bigr)=0.
\]
Corollary~\ref{cor:reg-injective} yields $b=cb$.  Galois descent for the subgroup generated by $c$ now gives
\[
 b\in\B(L)^{\langle c\rangle}=\B(L\cap\R).
\]
Neumann's criterion~\cite[Thm.~2.14]{Neu11} identifies precisely such differences with stable scissors congruence.  Its use with rational Bloch groups loses no information: the hyperbolic scissors group is uniquely divisible, hence has no torsion~\cite[Thm.~1.6]{Neu98}.  Equivalently, the scissors class is the image of the anti-invariant Bloch class, up to the factor $2$, and division by this factor is legitimate.  The last assertion is the compact/noncompact cancellation statement recalled in~\cite[\S2.7]{Neu11}.
\end{proof}

This application uses the anti-invariant Bloch regulator only over algebraic numbers.  It does not assume a rigidity theorem identifying all Bloch classes over $\C$ with algebraic classes.  The implication from conditional regulator injectivity and Neumann's criterion is immediate, and is included for its relevance to the original question.

\section{Final remarks}\label{sec:remarks}

\subsection{What already follows for general manifolds}\label{sec:arithmetic-prior}
The existence of infinitely many independent manifold volumes is already an immediate consequence of the announced period theorem and standard arithmetic constructions.  Choose distinct primes $p_j$, and let $F_j=\Q(\sqrt{-p_j})$.  A torsion-free finite-index subgroup of the Bianchi group $\operatorname{PSL}_2(\mathcal O_{F_j})$ gives a finite-volume hyperbolic manifold $N_j$ with invariant trace field $F_j$; see~\cite{MR03}.  Its Bloch invariant is a nonzero element of the one-dimensional space $\B(F_j)$.  In a finite multiquadratic compositum, these spaces are distinct quadratic-character eigenspaces, so their nonzero classes are independent.  They are anti-invariant.  Theorem~\ref{thm:period}, or directly~\cite[Cor.~1.3]{Goe26}, therefore makes their volumes jointly algebraically independent with $\pi$.

Milnor already discussed Bianchi-group volumes in connection with his rational-angle conjecture~\cite[p.~169]{Mil80}.  The preceding argument proves the general infinite-rank statement without the twist-knot calculation.  It also shows why the classical ratio questions, universal irrationality, Milnor's conjecture, and stable scissors congruence should be credited as conditional applications of the period input and existing geometric results.  The Galois theorem and the resulting uniform knot-family independence supply the additional content of this paper.

\subsection{The rational spherical simplex problem}\label{sec:spherical}
The rational simplex assertion discussed in~\cite{Pak17} says that a spherical tetrahedron whose dihedral angles lie in $\pi\Q$ has volume in $\pi^2\Q$.  Its modern form is also known as the Cheeger--Simons rational simplex problem~\cite{CS85}.  The paper communicated by Lewko~\cite{Lew26} already gives a negative answer under A and B.  To make the example concrete, take the orthoscheme whose three nonright angles along a path are $\pi/3,3\pi/5,\pi/3$; all other dihedral angles are $\pi/2$.  Its Gram matrix of outward unit normals, with $a=\cos(3\pi/5)$, is
\[
 G=\begin{pmatrix}
 1&-1/2&0&0\\-1/2&1&-a&0\\0&-a&1&-1/2\\0&0&-1/2&1
 \end{pmatrix},\qquad
 \det G=\frac9{16}-a^2=\frac{3+2\sqrt5}{16}>0.
\]
The leading principal minors are positive, so this is a nondegenerate spherical tetrahedron.  Under $\sqrt5\mapsto-\sqrt5$, the determinant becomes $(3-2\sqrt5)/16<0$.  The connected-tree criterion of~\cite[Thm.~1.1]{Lew26} gives $\vol(T)/(2\pi^2)$ transcendental.  This is an already stated conditional counterexample to the rational simplex assertion, not a new disproof furnished by the twist-knot theorem.

\subsection{Which conjectures are not proved here}\label{sec:scope}
The regulator statement established here has domain $\B(\Qbar)^-$.  The pre-Bloch group $\Pq(\Qbar)^-$ is larger: a general symbol $[z]$ has nonzero boundary $z\wedge(1-z)$.  Such a symbol does not define the two-step extension used in Section~\ref{sec:hypotheses}.  Consequently this argument does not prove the full conjecture that all dilogarithm relations at algebraic arguments arise from the standard functional relations.  Neumann distinguishes that question from Milnor's cyclotomic conjecture in~\cite[p.~395]{Neu98}.

Nor have we proved Dehn-invariant sufficiency for arbitrary polyhedra with transcendental shape parameters, Bloch rigidity over $\C$, or Neumann's trace-field realization and Bloch-generation conjectures~\cite{Neu98,Neu11}.  The rational-polyhedron question in~\cite[slide~26]{Pak17} should likewise be distinguished from the manifold statements: Corollary~\ref{cor:polyhedra} gives explicit examples, not a theorem about every rational polyhedron.

Finally, the deformation conjecture in Neumann--Zagier's volume paper is distinct from the irrationality questions in its introduction.  Yoshida's work~\cite{Yos85} addresses that complex-volume conjecture.  No new resolution of that already studied deformation statement is claimed here.

\appendix
\section{The classical cyclotomic Bloch basis}\label{app:cyclotomic}
We include a proof to clarify that the input in Corollary~\ref{cor:milnor} uses the full regulator vector, not the conjecturally injective single coordinate.  No transcendence assumption is used in this appendix.

\begin{proposition}\label{prop:cyclotomic-basis}
For every $N\geq3$, the classes
\[
 [\zeta_N^a],\qquad 0<a<N/2,\quad\gcd(a,N)=1,
\]
form a $\Q$-basis of $\B(\Q(\zeta_N))$.
\end{proposition}

\begin{proof}
Membership in the Bloch group follows because $\zeta_N^a$ is torsion.  Put $G_N=(\Z/N\Z)^\times$, choose the upper-half representatives $A_N$, and write $h(a)=D(\zeta_N^a)$.  The matrix of all complex regulator coordinates of the displayed classes is
\[
 R_N=(h(ab))_{a,b\in A_N}.
\]
We prove that it is invertible.  For an odd Dirichlet character $\chi$ modulo $N$, let $\chi^*$ be its primitive inducing character, with conductor $f$, and put
\[
 \lambda_\chi=\sum_{a\in G_N}\overline{\chi(a)}\,h(a).
\]
The Fourier series $D(e^{2\pi it})=\sum_{n\geq1}\sin(2\pi nt)/n^2$ gives
\begin{equation}\label{eq:char-formula}
 \lambda_\chi=\frac{\tau(\overline{\chi^*})}{i}\frac fN\,
 L(2,\chi^*)\prod_{\substack{p\mid N\\p\nmid f}}
       \bigl(1-p\overline{\chi^*(p)}\bigr),
\end{equation}
where $\tau$ denotes the primitive Gauss sum.

Here is a derivation including imprimitive characters.  Put $Q_0=\prod_{p\mid N,\ p\nmid f}p$.  Inclusion--exclusion gives
\[
 \sum_{a\in G_N}\overline{\chi(a)}e^{2\pi ian/N}
 =\sum_{e\mid Q_0}\mu(e)\overline{\chi^*(e)}
   \sum_{b\bmod N/e}\overline{\chi^*(b)}e^{2\pi ibn/(N/e)}.
\]
For $t=N/(ef)$, the inner sum vanishes unless $t\mid n$, in which case it equals $t\tau(\overline{\chi^*})\chi^*(n/t)$.  Oddness replaces the sine sum by the exponential sum divided by $i$.  Absolute convergence allows summation over $n$, yielding
\[
 \lambda_\chi=\frac{\tau(\overline{\chi^*})}{i}L(2,\chi^*)
       \sum_{e\mid Q_0}\mu(e)\overline{\chi^*(e)}\frac{ef}{N},
\]
which is \eqref{eq:char-formula}.  Every factor is nonzero: the primitive Gauss sum has absolute value $\sqrt f$, the Euler product gives $L(2,\chi^*)\ne0$, and $|p\overline{\chi^*(p)}|=p>1$.

Convolution by $h$ is therefore invertible on the odd functions on $G_N$, since its eigenvalues on the odd characters are the nonzero $\lambda_\chi$.  In the upper-half basis its matrix is $2(h(ba^{-1}))_{a,b\in A_N}$.  Inversion of representatives only permutes columns and changes signs, so $R_N$ is also invertible.  The classes are thus rationally independent.  Borel's rank formula \eqref{eq:borel-rank} gives dimension $\varphi(N)/2=|A_N|$, proving that they form a basis.
\end{proof}

\bigskip

\noindent\textcolor{blue}{\textbf{AI disclaimer.}
This manuscript was generated by ChatGPT-6 Astra Pro in response to Igor Pak's prompts.  Igor Pak is listed as communicator, rather than as an author.  He takes no credit for the results; the communicated status does not certify that he has checked the statements or proofs. }

\end{document}